\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{RGB}{21,76,102}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Ayu Tukimiya},pdftitle={Free arrangements with isomorphic complements and equal Tutte polynomials}]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\OS}{\operatorname{OS}}
\newcommand{\spn}{\operatorname{span}}
\begin{document}
\begin{center}
{\LARGE\bfseries Free arrangements with isomorphic complements\\[3pt]
and equal Tutte polynomials\par}
\medskip
{\large Ayu Tukimiya\par}
\end{center}

\begin{abstract}
We construct two supersolvable arrangements of thirteen hyperplanes
in complex four-space whose central and projective complements are
algebraically isomorphic. Their matroids are 3-connected and
inerectible and have the same Tutte polynomial, yet they are
nonisomorphic. A fractional linear transformation identifies the
complements. A separate bijection between subsets preserves size and
rank. The two matroids differ in whether two intrinsically specified
pairs of points have a common endpoint.
\end{abstract}

\section{Reconstruction with a prescribed Tutte polynomial}

For a central complex hyperplane arrangement $\A$, write $M(\A)$ for the
matroid of its defining forms, $C(\A)$ for the complement of the union
of the hyperplanes, and $U(\A)=C(\A)/\C^\times$ for the projective
complement. We ask how much of the linear dependence among the forms
can be recovered from the complement together with the Tutte polynomial.
Throughout, an isomorphism of Orlik--Solomon algebras is a graded algebra
isomorphism with no prescribed matching of generators.

Falk's Problem~3.12 \cite[p.~695]{F} asks whether two simple matroids
are isomorphic if and only if their Orlik--Solomon algebras are
isomorphic, assuming that both matroids are inerectible and parallel-irreducible, that is,
excluding truncations and nontrivial one-point parallel connections. Kawahara's final conjecture
\cite[p.~107]{K} makes the same assertion. His closing question on that
page replaces the algebraic hypothesis by a topological one. Under
the same exclusions, do homeomorphic arrangement complements force
isomorphic matroids?

We give a negative answer even when the Tutte polynomial is supplied
in addition to either invariant.

\begin{theorem}\label{main}
There exist two rationally defined arrangements of thirteen hyperplanes
in $\C^4$ with the following properties.
\begin{enumerate}
\item Their central complements are algebraically isomorphic by a map
commuting with scalar multiplication. Their projective complements
are algebraically isomorphic and their integral Orlik--Solomon
algebras are isomorphic.
\item Their matroids have equal Tutte polynomials and are nonisomorphic.
\item Both matroids are simple, 3-connected and inerectible of rank four.
Both arrangements are supersolvable and free with exponents $(1,4,4,4)$.
\end{enumerate}
\end{theorem}

\subsection*{The two arrangements}
In coordinates $x,y,z,w$ put $d_j=z+jy$. Define
\begin{align*}
 D&=\{y,z,d_2,d_{-1},d_1\}, & W&=\{0,y,z,d_2\},\\
 X_A&=\{0,-d_1,d_1/2,y\}, & X_B&=\{d_2,0,2d_2/3,d_1\}.
\end{align*}
For $i=A,B$ take $\A_i$ to consist of the zero hyperplanes of the forms
\begin{equation}\label{blocks}
 D,\qquad \{x-a:a\in X_i\},\qquad \{w-b:b\in W\}.
\end{equation}
Regard the offsets in $X_i$ and $W$ as points in the plane of
linear forms in $y,z$. Every pair within either set determines
a direction in $D$. Passing from $X_A$ to $X_B$ interchanges two
directions. Their incidences in $W$ distinguish the matroids.

\newpage
\subsection*{Why impose both exclusions?}
An ordinary parallel connection joins two matroids at a point $p$,
retaining $p$. The ground sets meet only at $p$ and the ranks add
with a correction of $-1$. We disregard one-point factors.
For arrangements, identify the two chosen forms in disjoint sets of
variables. Setting their common value to one gives the product of
the projective complements, independently of the joining points.
The central complement has an extra $\C^\times$ factor
\cite[Cor.~4.3]{FP}, \cite[Prop.~6.1]{LLM}. The latter proof gives
a variety isomorphism in establishing the stated diffeomorphism.

Truncating a rank-$(r+1)$ matroid keeps the independent sets of size
at most $r$. A rank-$r$ matroid is \emph{inerectible} if it has no
such parent on the same set. Truncation can erase a parallel connection.
Indeed in a proposed nontrivial connection of a simple truncation,
both factor ranks would be at least two, hence below $r$. They would
be unchanged in the parent, where submodularity at $p$ would bound
the total rank by their sum minus one, namely $r$. Yet isomorphic
rational Orlik--Solomon algebras of central arrangements remain
isomorphic after truncation \cite[Lemmas~6.8--6.9]{LLM}. This motivates
the second exclusion \cite[Thm.~3.11]{F}, \cite[pp.~106--107]{K}.
See \cite[Rem.~6.10]{LLM} for a caveat about the original proof.

Eschenbrenner and Falk \cite[Conj.~5.4]{EF} proposed reconstruction from
the homotopy type of the central complement for connected matroids.
Falk and Randell \cite[Problem~1.5]{FR} sought a counterexample with both
matroids also inerectible. Le, Lowen and McCullough answered both questions
in \cite[Example~6.7 and Lemma~6.11]{LLM}. They join two copies of a
seven-element rank-three matroid in different ways. Even the two
supersolvable choices $(1,4)$ and $(4,4)$ give distinct matroids
\cite[Rem.~6.13]{LLM}. In Theorem~\ref{main} two rank-three flats
share a five-point line, and 3-connectivity excludes a parallel
connection at any single point.

\section{An isomorphism of complements}\label{iso}
Keep $y,z,w$ fixed and change the first coordinate by
\[
 x'=\frac{d_1d_2}{x+d_1},\qquad x=\frac{d_1d_2}{x'}-d_1 .
\]
On $C(\A_A)$ the denominator $x+d_1$ and both numerator factors are
units. The remaining three target forms pull back to
\[
 x'-d_2=\frac{-d_2 x}{x+d_1},\qquad
 x'-\frac{2d_2}{3}=\frac{d_2(d_1-2x)}{3(x+d_1)},\qquad
 x'-d_1=\frac{d_1(y-x)}{x+d_1}.
\]
Thus the image lies in $C(\A_B)$. Conversely $x'$ is a unit there,
so the inverse formula gives $x+d_1\ne0$, and these identities
exclude $x=0,d_1/2,y$. Both maps are regular and inverse to one
another. Homogeneity of degree one gives equivariance, and restricting
to the global chart $y=1$ gives the projective isomorphism.

Write $\OS(M)$ for the exterior algebra over $\Z$ on degree-one generators
$e_f$ modulo the boundaries of circuit monomials, with graded derivation
$\partial e_f=1$. By the integral cohomology presentation
\cite[Lemma~5]{Bri}, \cite[Thm.~5.2]{OS} (see \cite[p.~9, n.~9]{LLM}),
\[
 \OS(M(\A))\simeq H^*(C(\A),\Z).
\]
The generator $e_f$ is the pullback by $f$ of the positive generator of
$H^1(\C^\times,\Z)$. Products of units therefore give sums of classes.
For example, $e_{x'}$ pulls back to $e_{d_1}+e_{d_2}-e_{x+d_1}$.
This proves the first assertion, and tensoring the circuit presentation
gives the isomorphism over any commutative coefficient ring with identity.

\newpage
\section{Equal Tutte polynomials and different incidences}\label{matroids}

Write $X$ for $X_A$ or $X_B$ and use the offsets in $X,W$ to
label the corresponding ground elements in \eqref{blocks}.
Number the offsets in each set from 1 to 4 in the order displayed
on the first page. The entry in column $ij$ below is the member of
$D$ proportional to the difference of offsets $i$ and $j$.
\begin{equation}\label{pairs}
\begin{array}{c@{\quad}cccccc}
\toprule
 &12&13&14&23&24&34\\
\midrule
 X_A&d_1&d_1&y&d_1&d_2&d_{-1}\\
 X_B&d_2&d_2&y&d_2&d_1&d_{-1}\\
 W&y&z&d_2&d_{-1}&d_1&y\\
\bottomrule
\end{array}
\end{equation}
For example, the difference in column $24$ of $X_A$ is $-d_1-y=-d_2$.
The first three offsets in each $X$ are collinear, and no three in
$W$ are collinear.

Write $E$ for the ground set. Let $V=\spn_{\C}\{y,z\}$. For a subset $S$ of the thirteen forms,
let $i(S)$ count how many of $X,W$ it meets. Let $D(S)$ consist
of $S\cap D$ and the directions of all pairs selected within $X$
or within $W$. Then
\begin{equation}\label{rank}
 r(S)=i(S)+\dim\spn D(S).
\end{equation}
Indeed, subtract one selected representative in each occupied set
from its other selected forms. The representatives are independent
modulo $V$, and $\spn S\cap V=\spn D(S)$.

\subsection*{A bijection of subsets}
Let $\sigma$ interchange $d_1,d_2$ and fix the rest of $D$.
Map a subset of the first matroid to one of the second as follows.
Apply $\sigma$ on $D$ and keep the same indices in $X$. For the
part in $W$ exchange the two subsets $\{1,4\}$ and $\{2,4\}$,
leaving every other subset of $W$ fixed. This is a size-preserving
bijection. For at most two selected points of $W$, the table shows
that the resulting direction set is exactly $\sigma(D(S))$. This preserves its span dimension since any two
distinct directions span $V$. For
three or more, the $W$ differences already span $V$ on both sides.
Thus \eqref{rank} gives the same rank in all cases, and the two sums
\[
 T_M(s,t)=\sum_{S\subseteq E}(s-1)^{4-r(S)}(t-1)^{|S|-r(S)}
\]
agree term by term under the bijection. For instance, a basis meets both
$X$ and $W$. Choosing two points or one point of $D$ gives $\binom52 4^2=160$
or $2\binom42 4\cdot4=192$ bases, since a pair excludes its own direction.
With none we get $(3+4)4=28$ from a noncollinear triple and a singleton,
and $6^2-7=29$ from two pairs (seven have matching directions), giving
$409$ in all.

\subsection*{Why no bijection of points works}
A line means a rank-two flat. The unique five-point line is $D$.
By \eqref{rank} a line meeting both offset sets has just two points,
and every other line distinct from $D$ contains at most three offsets
and one point of $D$. Two points outside $D$ belong to the same
offset set precisely when their line meets $D$. Of the two sets so
recovered, $X$ is the one containing a collinear triple.

Consequently two points of $D$ are intrinsic. One lies on no line
through a pair in $X$, and the other lies on the line of the triple.
They are $z$ and $d_1$ in case $A$, and $z$ and $d_2$ in case $B$.
Each specifies a unique pair in $W$ by the same incidence rule.
By \eqref{pairs} the two pairs are $13,24$ in case $A$ and $13,14$
in case $B$. They are disjoint in the first matroid and intersect
in the second.

\newpage
\section{Connectivity, supersolvability and freeness}\label{struct}

The rank formula gives simplicity and rank four. In any partition
$S,T$ into nonempty parts, interchange the parts if necessary so that $S$ contains at least two elements of
$D$. If $S$ meets both offset sets, $r(S)=4$ and $r(T)\ge\min(2,|T|)$.
If it misses one or both, $T$ contains the missing sets in full.
Each is noncollinear, so the ranks are at least $3,3$ or $2,4$,
respectively. Thus $r(S)+r(T)-4\ge\min(2,|S|,|T|)$,
proving 3-connectivity. A nontrivial parallel connection would give
$r(S)+r(T)-4\le1$ by placing the join on one side. Both parts can
have size at least two unless a factor has just two elements, in
which case simplicity forces a coloop, contradicting connectivity.

The basis $y,z,x,w$ generates all of $D$ by three-element circuits,
then every other form by a circuit with $x$ or $w$ and a point of $D$.
Any rank-five erection preserves these circuits, so the same four
elements would span it, a contradiction.

The flats $\varnothing,\{y\},D,D\cup X,E$ form a maximal modular
flag. Indeed they are flats by \eqref{rank}. For any flat $H$,
$\spn H\cap V$ is spanned by $D(H)\subseteq H$.
Likewise $\spn H\cap\spn(D\cup X)$ is generated by $H\cap(D\cup X)$
and differences of selected $W$ forms, whose directions also belong
to $H\cap D$ by flatness. Thus for $K=D,D\cup X$ the intersection of
the spans equals $\spn(H\cap K)$. This gives the modular identity
$r(H)+r(K)=r(H\cup K)+r(H\cap K)$, automatic for the other three flats.

The flag proves supersolvability and hence freeness
\cite[Thm.~4.2]{JT}. We exhibit a basis to verify the exponents
directly. A polynomial derivation $\theta$ is logarithmic if every
defining form $f$ divides $\theta(f)$. Freeness means that the module of
these derivations over the polynomial ring is free. The degrees of a
homogeneous basis are the exponents. Put
\[
 F=z d_2 d_{-1}d_1,\qquad Q_G(s)=\prod_{a\in G}(s-a).
\]
For $X=X_A$ or $X_B$, take the Euler derivation, $Q_X(x)\partial_x$,
$Q_W(w)\partial_w$ and the derivation
$\theta=F\partial_z+P_X(x)\partial_x+P_W(w)\partial_w$, where
\begin{align*}
 P_{X_A}(x)&=xF/d_1+2zx(x+d_1)(x-d_1/2),\\
 P_{X_B}(x)&=xF/d_2-3zx(x-d_2)(x-2d_2/3),\\
 P_W(w)&=w(w-y)\bigl(d_2d_1-(2z+y)(w-z)\bigr).
\end{align*}
These are polynomials. The first three derivations are visibly
logarithmic. For the fourth, $\theta(y)=0$ and $\theta(d_j)=F$
for every $d_j\in D$. In the displayed order of the offsets,
substitution gives
\[
 P_{X_A}(X_A)=(0,-F,F/2,0),\quad P_{X_B}(X_B)=(F,0,2F/3,F),
 \quad P_W(W)=(0,0,F,F).
\]
Thus $P_G(a)=\theta(a)$ at each offset, so $s-a$ divides
$\theta(s-a)$ for $s=x,w$ and its corresponding $G$.

The coefficient determinant is, up to sign, $yFQ_X(x)Q_W(w)$,
the product of the defining forms. Replacing any column by a
logarithmic derivation gives a determinant divisible by every $f$,
since modulo $f$ its normal annihilates every column.
Cramer's rule gives a free basis of degrees $1,4,4,4$.
This completes the proof of Theorem~\ref{main}.

\newpage
\section{Consequences for reconstruction}

The incidence in Section~\ref{matroids} rules out a matroid isomorphism.
By Section~\ref{struct} both exclusions in Falk's Problem~3.12 hold on
both sides. The integral isomorphism extends to $\C$, disproving
the implication from algebra to matroid in both Problem~3.12 and
Kawahara's final conjecture. The reverse implication
follows from the circuit presentation. For Kawahara's closing question
the required homeomorphism is supplied by the algebraic isomorphism
of central complements itself. The same pair works for projective
complements.

There are two separate reconstruction questions here. Does the
Orlik--Solomon algebra determine the Tutte polynomial? And if both
are known, do they determine the matroid? For the first question,
Eschenbrenner and Falk \cite[Thm.~1.1]{EF} gave negative examples
and Cordovil and Forge \cite[\S3]{CF} treated connected examples.
For simple matroids of rank at most three, Luo, Wu and Lai
\cite[Thm.~1.2]{LWL} proved an affirmative answer over $\C$.
Theorem~\ref{main} answers the second question negatively even
for 3-connected, inerectible matroids of supersolvable arrangements.

\subsection*{A distinction for pointed matroids}
Falk's Problem~3.13 \cite[p.~695]{F} uses irreducibility in the
pointed category and allows a change of base point in the conclusion.
We take a change of base point to move the mark on the underlying
matroid. By \cite[Def.~3.2 and Lemma~3.5]{F}, the pointed algebra
at $p$ is generated by $e_f-e_p$, and the sum of pointed matroids
is parallel connection at the marked point. The subalgebra is independent
of $p$ by subtraction. Geometrically it is the pullback of
$H^*(U(\A),\Z)$. Indeed in the splitting
$C(\A)\simeq U(\A)\times\C^\times$ given by $p$, the classes of
$f/p$ come from the first factor and $e_p$ from the second.
Restricting the generators to the section $p=1$ proves the claim. The projective isomorphism in Section~\ref{iso} therefore gives
isomorphic pointed algebras.
Section~\ref{struct} gives irreducibility for every mark. Moving the mark preserves the incidence of the two pairs in $W$.

If irreducibility is required only at the specified point, there is
already a counterexample by changing the marks in the two supersolvable examples
of \cite[Example~6.7]{LLM}. A sum at $q$ has disconnected contraction by
$q$, since the two nonempty sides after contraction have ranks adding
to the total. In the rank-three factor of \cite[Fig.~3]{LLM} the
lines of size at least three are
\[
 124,\quad135,\quad236,\quad4567 .
\]
These lines connect the factor by circuits. They also show why
the Tutte polynomial distinguishes the earlier examples. Of
$\binom73-3-\binom43=28$ bases, $\binom62-2=13$ contain point~1
and $\binom62-1-\binom32=11$ contain point~4. Choose two factor bases, at least one containing the join.
Take their union, dropping the join if it occurs only once. The five
points still span, since a factor basis spans the join.
Conversely a basis containing the join restricts to two bases.
One avoiding it splits as three points and two, and the latter pair
must be independent with the join since the three span it. Thus the counts for
$(1,4)$ and $(4,4)$ are $28^2-15\cdot17=529$ and $28^2-17^2=495$.

Mark point $7$ of the first
factor, distinct from the joining point $p$ in both examples.
Contracting $7$ in this factor gives rank two with four parallel
classes $\{1\},\{2\},\{3\},\{4,5,6\}$, hence a connected matroid.
The second factor is unchanged in the contraction, since the factor
spans meet only in the span of $p$. The two connected restrictions
still share $p$ and cover the contraction, so the contraction is
connected. Both marked matroids are therefore irreducible at the
chosen mark and are inerectible by \cite[Lemma~6.11]{LLM}. Their
pointed algebras agree by the product description of their projective
complements. This argument needs a mark away from the join. The pair in Theorem~\ref{main} works for every mark.

\newpage
\section{Formal verification in Lean}
The Lean declaration \texttt{EqualTutteArrangements.main\_theorem} proves all three
parts of Theorem~\ref{main} for the two families in~\eqref{blocks}.
For the central complements, the formalization verifies the regularity
of the two inverse maps and their equivariance under scalar multiplication.
It represents each projective complement by the slice $y=1$ and proves
that each orbit meets this slice exactly once. In both cases it also
constructs the corresponding isomorphism of coordinate rings and checks
its action on points.

For the integral Orlik--Solomon algebras, the formal proof takes a
different route from Section~\ref{iso}. It checks directly that the
substitutions on degree-one generators respect the circuit relations
and induce mutually inverse graded algebra maps over $\Z$.
The comparison with singular cohomology and the identification of the
slice with an open subscheme of $\operatorname{Proj}$ lie outside the
formalization.

The formal proof uses the subset bijection and the incidence obstruction
of Section~\ref{matroids}. It verifies the structural properties in
Section~\ref{struct}, including freeness by the explicit homogeneous
basis of logarithmic derivations. The Lean sources and build instructions
are available at \url{https://github.com/satoof2/equal-tutte-arrangements}.

\raggedright
\bibliographystyle{plain}
\bibliography{refs}
\end{document}